\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,microtype,hyperref}
\hypersetup{hidelinks,pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newsavebox{\statementbox}
\newenvironment{resultbox}{\par\nopagebreak\addvspace{6pt}\noindent
\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{.4pt}%
\begin{lrbox}{\statementbox}\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}\begin{theorem}}%
{\end{theorem}\end{minipage}\end{lrbox}\fbox{\usebox{\statementbox}}\par\smallskip}

\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}

\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks
\title{Lower spectral levels of Hankel moment matrices\\and the role of local kernels}
\author{Sultan Zhanakhmetov\\\small Independent researcher, Almaty, Kazakhstan}
\date{December 31, 2026}
\begin{document}
\maketitle
\begin{abstract}
We compare the smallest eigenvalues of Hankel moment matrices on $[0,1]$ with those of the Hilbert matrix. After normalization by the reproducing kernel at $-1$, the comparison has logarithmic error $O((j+1)/N)$ at distance $j=o(N)$ from the bottom if the Jacobi coefficients approach their free values at rate $O(l^{-2})$. For a continuous positive modification of a Jacobi weight the error is $o(1)$. Under mere convergence of the recurrence we obtain a moving normalization for $j=o(\sqrt N)$ and show why it cannot in general be frozen. For fixed indices an exterior power argument separates the contribution of the concentrating measures from that of the kernel derivatives. We illustrate the distinction on Cauchy matrices, Gaussian matrices and square Fourier blocks.
\end{abstract}

\section{Three questions at the lower edge}
How many of the smallest levels of a moment matrix resemble those of the Hilbert matrix? A related question arises even for matrices without a moment representation. Why do ratios of small eigenvalues sometimes contain a factorial, sometimes its square, and sometimes neither? The link between the questions is the inverse matrix. In the examples below, its largest levels are determined by a small neighborhood of a maximum. For a fixed index, a few derivatives of the local kernel determine the answer. As the index grows, we must control the error across an increasing number of levels. For Hankel matrices the three-term recurrence provides that control.

Let $\omega$ be a finite positive measure with infinite support contained in $[0,1]$. We write
\[
 H_N(\omega)=\left(\int t^{i+l}\dd\omega(t)\right)_{0\le i,l<N},\qquad
 \lambda_1(\omega)\ge\cdots\ge\lambda_N(\omega)>0.
\]
A subscript $0$ or argument $0$ for the measure denotes Lebesgue measure. The orthonormal polynomials with positive leading coefficients satisfy
\[
 tp_l=a_{l+1}p_{l+1}+b_lp_l+a_lp_{l-1},\qquad a_0=0.
\]
Set $K_N^\omega=\sum_{l<N}|p_l(-1)|^2$, $j=N-k$ and
\[
 D_{N,j}=\log\frac{\lambda_{N-j}(\omega)/\lambda_N(\omega)}
 {\lambda_{N-j}(0)/\lambda_N(0)}.
\]
In particular $j=0$ means the smallest eigenvalue. All uniform assertions concern a fixed measure and all integers from zero to any sequence of cutoffs in the stated range.

\begin{resultbox}[Transfer of the lower profile]\label{transfer}
Suppose $|a_l-1/4|+|b_l-1/2|=O((l+1)^{-2})$ for $l\ge1$. Then uniformly for $j=o(N)$,
\begin{equation}\label{profile}
 \left|\log\frac{K_N^\omega\lambda_{N-j}(\omega)}{K_N^0\lambda_{N-j}(0)}\right|
 \le C_\omega\frac{j+1}{N},\qquad |D_{N,j}|\le C'_\omega\frac jN .
\end{equation}
For $\dd\omega=t^\alpha(1-t)^\beta g(t)\dd t$ with $\alpha,\beta>-1$ and $g$ positive and continuous on $[0,1]$, both left sides are $o(1)$ in the same range.
\end{resultbox}

The comparison is with the actual Hilbert spectrum. Its simplest factorial approximation already needs a correction at $j$ of order $\sqrt N$. We next relax the rate assumption on the recurrence and retain a finite-dimensional normalization.

Two features of the recurrence enter the formula. The number $\beta_N$ measures how sharply $|p_N|^2$ peaks at $-1$ on the unit circle. It is the negative second angular derivative of $\log|p_N|^2$ there, divided by $N$. To describe the other feature, we use the resolvent $U$ at the point $-1$ in the convention below. The spectral measure $\nu_N$ of $U$ in the direction $Ue$ describes the end of the recurrence, where $e$ is the last coordinate vector. Its monic orthogonal polynomials have squared norms $h_j$.

Let $J_N$ be the leading Jacobi block and put
\[
 U=(I+J_N)^{-1},\quad \beta_N=\frac2N\operatorname{tr}(U-U^2),\quad
 \nu_N(f)=\frac{\av{Ue,f(U)Ue}}{\|Ue\|^2}.
\]
For a positive measure $\nu$ write $h_j(\nu)$ for the minimum squared $L^2(\nu)$ norm of a monic polynomial of degree $j$. Here $h_j=h_j(\nu_N)$, $h_0=1$.

\begin{resultbox}[Moving normalization]\label{moving}
If $a_l\to1/4$ and $b_l\to1/2$, then uniformly for $j=o(\sqrt N)$,
\begin{equation}\label{movinglaw}
 \lambda_{N-j}(\omega)=\frac{\sqrt{2\pi N\beta_N}}{K_N^\omega}
 \frac{(N\beta_N)^j}{j!\,h_j}\left(1+O_\omega((j+1)^2/N)\right).
\end{equation}
For each fixed $j$, $\beta_N\to\beta_*=1/(2\sqrt2)$ and $h_j\to64^{-j}$. Thus the ratio to the minimum is asymptotic to $(16\sqrt2 N)^j/j!$.
\end{resultbox}

\paragraph{How the three results fit together.}
As $j$ grows, the reference for comparison changes. The factorial formula loses relative accuracy on the scale $\sqrt N$, but comparison with the actual Hilbert eigenvalue remains valid much farther into the spectrum.

\begin{center}
\small
\renewcommand{\arraystretch}{1.19}
\begin{tabular}{@{}p{.15\linewidth}p{.34\linewidth}p{.44\linewidth}@{}}
\toprule
Index & Result & Hypotheses \\
\midrule
Fixed $j$ & Theorem~\ref{jets}. Local singular values from derivative minors &
Concentrating measures with moment limits, smooth local kernels and nondegenerate minors as in Section~\ref{local}.\\
\addlinespace
$j=o(\sqrt N)$ & Theorem~\ref{moving}. Absolute levels with $\beta_N$ and $h_j$ &
Hankel moments with $a_l\to1/4$ and $b_l\to1/2$. No rate is required.\\
\addlinespace
$j=o(N)$ & Theorem~\ref{transfer}. Relative comparison with the Hilbert profile &
Recurrence errors of order $O(l^{-2})$ for the rate, or a Jacobi weight with a positive continuous factor for qualitative comparison.\\
\bottomrule
\end{tabular}
\end{center}

We follow this order in the proofs. Section~\ref{local} identifies the source of the factorial. Sections~\ref{arc} and~\ref{freeze} show why its scale can depend on $N$ even at $j=\lfloor\log N\rfloor$. Section~\ref{comparison} compares whole profiles, and Section~\ref{scales} uses the Hilbert asymptotics to locate the first correction.

\paragraph{Relation to the companion paper.}
For positive continuous weights the companion paper \cite{individual} describes the weight dependence of each level uniformly for $k\ge\delta N$ with any fixed $\delta>0$. Its Lemma~6.1 gives the qualitative comparison in \eqref{profile} for these weights near the bottom. Here we give a rate under a recurrence hypothesis and determine when one can replace the moving factors by their limits. The distinction matters even for indices growing as slowly as $\log N$.

\paragraph{Background.}
The extremal problem goes back to Szeg\H{o} \cite{sz} and Widom and Wilf \cite{WW}. Chen and Lawrence \cite{CL} and Chen and Lubinsky \cite{CLu} study small eigenvalues for weights on unbounded intervals. See Kalyabin \cite{kal} for Hilbert type matrices and Zhu et al.\ \cite{Z} for Jacobi weights. Berg, Chen and Ismail \cite{BCI} and Berg and Szwarc \cite{BS} relate the small spectrum to the moment problem. Our focus is the relative error for an indexed family growing with the matrix size. For kernel matrices on fixed nodes the flat limit studied by Barthelm\'e and Usevich \cite[Theorem 4.2 and Corollary 4.3]{BU} already involves Vandermonde determinants and ratios of derivative minors. We use two possibly different measures, two scales and a rectangular operator. The central Hilbert regime is treated in \cite{central}. For the related exponential conditioning problem for Fourier blocks see Shah and Urschel \cite{SU}. We make no priority claim for the Fourier example.

\section{A fixed number of levels}\label{local}
Let $\mu_N,\eta_N$ be probabilities on fixed compact real intervals containing zero. The laws of $X=x/\varepsilon$ and $Y=y/\delta$ converge in moments through order $2J+2$ to $\mu,\eta$, respectively, where $\varepsilon,\delta\to0$ are positive and $J$ is fixed. Assume $h_j(\mu)h_j(\eta)>0$ for $0\le j\le J$. Consider
\[
 T_N f(x)=b_N^*\int K_N(x,y)f(y)\dd\eta_N(y),\qquad b_N^*>0,
\]
as a map to $L^2(\mu_N)$. Here $b_N^*$ is a scale and $K_N(x,y)$ a local kernel. Assume continuous uniformly bounded mixed derivatives through orders $(J,J)$ on the rectangle, and for every $x_N,y_N\to0$,
\[
 \frac{\partial_x^a\partial_y^b K_N(x_N,y_N)}{a!b!}\longrightarrow c_{ab}
 \quad(0\le a,b\le J).
\]
Set $D_r=\det(c_{ab})_{0\le a,b<r}$, $D_0=1$, $d_j=D_{j+1}/D_j$.
\begin{resultbox}[Local singular values]\label{jets}
If $D_1,\ldots,D_{J+1}$ are nonzero, then
\begin{equation}\label{jetlaw}
 s_{j+1}(T_N)=b_N^*(\varepsilon\delta)^j|d_j|
 \sqrt{h_j(\mu)h_j(\eta)}(1+o(1)),\quad 0\le j\le J .
\end{equation}
Zero summands and perturbations of operator norm $o(b_N^*(\varepsilon\delta)^J)$ are allowed.
\end{resultbox}
\begin{proof}
For $r\le J+1$ the exterior power, extended by zero on the orthogonal complement of alternating tensors, has kernel $(b_N^*)^r\det[K_N(x_i,y_l)]/r!$. Expansion on alternating functions proves the factor $1/r!$. Its norm is the product of the largest $r$ singular values by singular value decomposition.

Apply divided differences to the rows and then to the columns. The determinant is $\Delta(x)\Delta(y)\det U_N$, where $\Delta(x)=\prod_{i<l}(x_l-x_i)$ and the entry $(a,b)$ of $U_N$ is the mixed divided difference on the first $a+1,b+1$ nodes. Integration of the mixed derivative over simplices of volumes $1/a!,1/b!$ bounds every entry and gives its limit $c_{ab}$ as the nodes approach zero, including coalescing nodes. Coincident rows or columns give zero on both sides of the determinant identity.

After division by $(b_N^*)^r(\varepsilon\delta)^{r(r-1)/2}$ the kernel differs from $D_r\Delta(X)\Delta(Y)/r!$ by $o(1)$ in Hilbert--Schmidt norm on the current scaled spaces. On bounded cubes this follows from the preceding limit. Outside a cube of radius $R$ use $|\Delta(X)|^2\le C_r\prod_i(1+|X_i|^{2r-2})$ and the analogous bound for $Y$. Independence and bounded moments of order $2r$ give squared tail norm $O_r(R^{-2})$.

The comparison kernel has rank one. Replacing the powers in the Vandermonde by monic orthogonal polynomials gives $\int\Delta(X)^2\dd\mu^{\otimes r}=r!\prod_{l<r}h_l(\mu)$, and the corresponding current integrals converge by moments. Thus the limiting norm is $|D_r|\prod_{l<r}\sqrt{h_l(\mu)h_l(\eta)}>0$. Divide consecutive products. The singular value perturbation inequality proves the last assertion.
\end{proof}

\subsection{Which factorial survives?}
Suppose the nonzero levels of an inverse matrix are $s_i(T_N)^a$, $a=1$ or $2$, in descending order. Take scales $N^{-1/2}$ and centered Gaussian limits of variances $v_x,v_y$. Rodrigues' formula gives $h_j=j!v^j$. Hence
\[
 \frac{\lambda_{N-j}}{\lambda_N}\sim
 \left[\frac{N^j}{j!(v_xv_y)^{j/2}}\left|\frac{d_0}{d_j}\right|\right]^a .
\]
The product of Hermite norms contains $\prod_{l<r}l!$ before taking the consecutive ratio. No large-argument Barnes expansion is needed.

If the limiting derivatives come from $A(x)B(y)(1-U(x)V(y))^{-\alpha}$, with $\alpha>0$, $U(0)=V(0)=0$ and $A(0)B(0)U'(0)V'(0)\ne0$, expansion in powers of $UV$ gives two triangular coefficient matrices with middle diagonal $(\alpha)_l/l!$. Therefore
\[
 d_j=A(0)B(0)[U'(0)V'(0)]^j(\alpha)_j/j!,\quad
 \frac{\lambda_{N-j}}{\lambda_N}\sim
 \left[\frac{(N/(\rho\sqrt{v_xv_y}))^j}{(\alpha)_j}\right]^a,
\]
where $\rho=|U'(0)V'(0)|$. For nonzero centers $u=U(0),v=V(0)$ with $uv\ne1$, replace $U,V$ by $(U-u)/(1-vU),(V-v)/(1-uV)$. The removed factor of $1-UV$ is $(1-vU)(1-uV)/(1-uv)$, so $\rho=|U'(0)V'(0)/(1-uv)^2|$.
\begin{center}
\begin{tabular}{lll}\toprule
Kernel & $d_j/d_0$ & factor after removing the geometric term, $a=1$\\\midrule
$(1-xy)^{-1}$ & $1$ & $1/j!$\\
$(1-xy)^{-2}$ & $j+1$ & $1/(j+1)!$\\
$e^{xy}$ & $1/j!$ & $1$\\
$\sum_{l\ge0}(xy)^l/(l!)^2$ & $1/(j!)^2$ & $j!$\\\bottomrule
\end{tabular}
\end{center}
These examples do not exhaust the possibilities. Even with variance one, a uniform limit on $[-\sqrt3,\sqrt3]$ has $h_2=4/5$ instead of $2$. For the first kernel and equal such laws the second ratio is $5N^2/4$ instead of $N^2/2$. If the derivatives degenerate, even the scale can change. For $1/(1-x^2y^2)$ use $x^2,y^2$ as coordinates on the even subspaces. Standard normal limits give variance two for each squared variable and a second singular value of relative size $2/N^2$.

\subsection{A counterexample with a fixed kernel}
For any prescribed $R_N\to\infty$ put $m=\min(\lfloor R_N\rfloor,\lfloor\log N\rfloor)$. In scaled coordinates take the $m$ midpoints on $[-m^{1/4},m^{1/4}]$ with probabilities proportional to $e^{-X^2/2}$. Assign total mass $e^{-2N^2}$ to $N-m$ additional distinct points of $[-1,1]$ disjoint from the first set, reducing the first mass accordingly. Use the same law on both sides with $x=X/\sqrt N$. All fixed moments converge to Gaussian moments by Riemann sums of mesh $2m^{-3/4}$ with uniformly small Gaussian tails. The matrix of $1/(1-xy)$ weighted by square roots of the masses is strictly positive definite by its first $N$ features. Its compression to the additional points has trace at most $4e^{-2N^2}/3$ for large $N$. Min--max bounds level $m+1$ by this trace, whereas the largest level is at least one. For the inverse the ratio is at least $3e^{2N^2}/4$, in place of the prediction $N^m/m!$. Thus even a fixed analytic kernel and convergence of every fixed moment do not imply a prescribed growing range.
\section{An exact integral for inverse minors}\label{arc}
Our goal is the absolute estimate in Theorem~\ref{moving}. The fixed-index argument of Section~\ref{local} gives no uniform control as the order of a minor grows. For Hankel matrices we can keep the Cauchy determinant exact and separate its two measures. One concentrates on a short arc about $-1$, while the other is the spectral measure $\nu_N$. We will compare consecutive minor sums by coupling a Gaussian matrix to its principal submatrix. Throughout this section we assume only the recurrence limits of Theorem~\ref{moving}.

\subsection{Localization on the circle}
Let $z=-e^{\ii\theta}$, $-\pi\le\theta\le\pi$, and $P(z)=(p_l(z))_{l<N}$. The recurrence gives
\[
 P(z)=a_Np_N(z)(zI-J_N)^{-1}e,\qquad
 K_N^\omega=a_N^2|p_N(-1)|^2\|Ue\|^2.
\]
For the coefficient matrix $A$ of the polynomials we have $AH_N A^*=I$. Parseval gives $\int PP^*\dd\theta/(2\pi)=AA^*$, with the spectrum of $H_N^{-1}=A^*A$. On a small fixed arc $|\theta|\le r$,
\[
 (zI-J_N)^{-1}e=-[I+(e^{\ii\theta}-1)U]^{-1}Ue.
\]
By the spectral representation for $U$ and removal of the scalar phase, the integral on this arc divided by $K_N^\omega$ is unitarily equivalent to the product of a factor and its adjoint. The factor maps $L^2(W(\theta)\dd\theta/(2\pi))$ to $L^2(\nu_N)$ with kernel
\[
 (1+(e^{\ii\theta}-1)u)^{-1},\qquad W(\theta)=|p_N(z)/p_N(-1)|^2.
\]
Here $e$ is cyclic because all interior edges are positive, and $U$ is invertible. For the zeros $t_l$ of $p_N$,
\[
 W=\prod_l\left(1-\frac{2t_l(1-\cos\theta)}{(1+t_l)^2}\right),\quad
 \log W=-B\theta^2/2+O(N\theta^4),\qquad B=N\beta_N .
\]
The differentiated remainder is $O(N|\theta|^3)$. The zeros are the eigenvalues of $J_N$. Traces of fixed powers divided by $N$ converge by finite paths to the moments of $1/2+\cos\theta/2$ under normalized angular measure. Polynomial approximation applied to $2t/(1+t)^2$ gives $\beta_N\to1/(2\sqrt2)$.

The omitted positive integral after normalization has norm $O(e^{-cNr^2})$. Indeed the product for each $p_l$ with $l\ge N/2$ is bounded by $e^{-cN\theta^2}$ since the sum of the zeros is $\operatorname{tr}J_l\sim l/2$. For lower degrees the ratio $|p_{l-1}(-1)/p_l(-1)|$ is at most $a_l\le1/2$ by the last resolvent entry and $\|J-I/2\|\le1/2$ for the infinite matrix. Sum the diagonal. We compare this absolute loss with the desired level below.

\subsection{A ratio of consecutive integrals}
Let $E_m$ be the elementary symmetric function of the eigenvalues of the normalized arc integral, $E_0=1$. Integration of the squared kernel minor with factor $(m!)^{-2}$ gives $E_m$ by the Hilbert--Schmidt norm of the exterior power. The squared Cauchy determinant is
\[
 |\Delta(e^{\ii\theta})|^2\Delta(u)^2
 \prod_{i,l}|1+(e^{\ii\theta_i}-1)u_l|^{-2}.
\]
With $x_i=\sqrt B\theta_i$, $c_N=(2\pi B)^{-1/2}$, we obtain
\begin{equation}\label{minor}
 E_m=c_N^m B^{-m(m-1)/2}\prod_{l<m}(l!\,h_l)\, Z_m .
\end{equation}
Indeed the squared Vandermonde has integral $m!\prod_{l<m}l!$ for standard normal probabilities and $m!\prod_{l<m}h_l$ on the other side. The normalized Gaussian Vandermonde law is the eigenvalue law of a complex Hermitian Gaussian matrix $G_m$ of density proportional to $e^{-\operatorname{tr}G_m^2/2}$ by the diagonalization Jacobian.

The factor $Z_m$ measures the error made by replacing the arc integral by its Gaussian approximation. We need only the ratio $Z_m/Z_{m-1}$. To see what changes when we remove one variable, separate three contributions.

First, $A$ measures the departure of the one-variable weight from a Gaussian. The pair term $D$ accounts for the difference between a chord of the circle and the corresponding arc.
\begin{align*}
 A(x)&=\log W(x/\sqrt B)+x^2/2,\quad
\end{align*}
We set $D(x,x)=0$ by continuity.

Next, fix the scaled angles $x=(x_1,\ldots,x_m)$. The Cauchy denominators multiply the spectral weight at $u$ by $e^{g_x(u)}$. The ratio $L_m$ records the resulting change in the integral over all spectral variables.
\begin{align*}
 g_x(u)&=-\sum_i\log[1-2u(1-u)(1-\cos(x_i/\sqrt B))],\\
 L_m(x)&=\frac{\int\Delta(u)^2\prod_l e^{g_x(u_l)}\dd\nu_N^{\otimes m}(u)}
 {\int\Delta(u)^2\dd\nu_N^{\otimes m}(u)} .
\end{align*}

Finally, add the three logarithmic contributions to obtain $F_m$. Averaging its exponential over the eigenvalues $x$ of $G_m$ gives $Z_m$ with the original arc restriction. We use the operator norm for $G_m$ and set $Z_0=1$.
\begin{align*}
 F_m(x)&=\sum_i A(x_i)+\sum_{i<l}D(x_i,x_l)+\log L_m(x),\\
 Z_m&=\mathbb E[\mathbf1_{\|G_m\|\le r\sqrt B}\exp F_m(x)],
\end{align*}

The next lemma controls the ratio even when the logarithm of a single integral can be as large as order $m^3/N$. Interlacing lets us estimate the change directly, saving one power of $m$.

\begin{lemma}\label{neighbor}
For $1\le m\le R_N+2$, $R_N=o(\sqrt N)$, one has $Z_m/Z_{m-1}=1+O(m^2/N)$ uniformly.
\end{lemma}
\begin{proof}
\textit{Step 1. Interlacing.}
Couple $G_m$ to its leading principal block $G_{m-1}$. Write $x,y$ for the two spectra and $s=\|G_m\|$. For a function on $[-s,s]$ the difference of the two sums is bounded by its supremum norm plus its variation by interlacing. On $s\le r\sqrt B$ the cost for $A$ is $O(s^4/N)$. For $D$ the supremum and variation with the second coordinate fixed are $O(s^2/N)$. Change the two counting measures successively in the double sum and use the zero diagonal. The cost is $O(ms^2/N)$.

Likewise $\|g_x-g_y\|_\infty\le Cs^2/N$ and $\|g_x\|_\infty\le Cms^2/N$. In $L_m$ first change the dimension at fixed $g_x$. The quotient of the normalized integrals is exactly $h_{m-1}(e^{g_x}\nu_N)/h_{m-1}(\nu_N)$ by the monic norm identity. Its log is bounded in modulus by $\|g_x\|_\infty$. Changing $g_x$ to $g_y$ then costs at most $(m-1)\|g_x-g_y\|_\infty$. Hence
\begin{align}
 |F_m(x)-F_{m-1}(y)|&\le C(s^4+ms^2)/N,\label{diff}\\
 |F_l|&\le C(\|G_l\|^2+l)\operatorname{tr}G_l^2/N,\quad l=m,m-1.\label{total}
\end{align}
The second bound holds on each matrix's own cutoff by $|A(x)|\le Cx^4/N$, $|D(x,y)|\le C(x^2+y^2)/N$ and $\|g_x\|_\infty\le C\sum x_i^2/N$.

\textit{Step 2. Normalized tails.}
For a unit vector $v$, $v^*G_mv$ is standard normal. A $1/4$-net of size at most $9^{2m}$ bounds $s$ by twice the largest absolute quadratic form on the net. Thus $\Pr(s^2>t)\le2e^{C_0m-c_0t}$. Also $\operatorname{tr}G_m^2$ has the chi-squared law with $m^2$ degrees of freedom. On $s^2\le Km$ for fixed large $K$, \eqref{total} gives $Z_l\ge e^{-C_Km^3/N}/2$ for both sizes.

On $t\le s^2\le2t$, $Km\le t\le r^2B$, each cutoff weight is bounded by $\exp(C't\operatorname{tr}G_m^2/N)$. By Cauchy--Schwarz and the moment generating function $(1-2v)^{-m^2/2}$, its expectation on this layer divided by $Z_l$ is at most
\[
 2\sqrt2\exp(C_0m/2-c_0t/2+C_1tm^2/N+C_Km^3/N).
\]
Choose $r$ small for the exponential moment, then $K$ large, then $N$ large so $(C_1+C_K/K)(R_N+2)^2/N<c_0/8$. This yields $O(e^{-ct})$ even if $m^3/N$ diverges. Beyond $r^2B$ only the smaller block contributes. Its cutoff weight is bounded by $\exp(C(r^2B+m)\operatorname{tr}G_m^2/N)$, giving relative loss $O(e^{-c'N})$ by the same argument.

Summing dyadic layers bounds the integral of $s^4+ms^2$ on the common cutoff by $O(m^2)$ against either normalized weight. Use $|e^F-e^G|\le|F-G|(e^F+e^G)$ with \eqref{diff} to obtain $|Z_m-Z_{m-1}|\le C(m^2/N)(Z_m+Z_{m-1})$. Absorption proves the lemma.
\end{proof}

\subsection{Recovering the index}
Let $\mu_i$ be the ordered levels on the arc and $r_m=E_m/E_{m-1}$. Equation~\eqref{minor} and Lemma~\ref{neighbor} give
\[
 r_m=c_N B^{-(m-1)}(m-1)!\,h_{m-1}(1+O(m^2/N)).
\]
Since $h_m\le h_{m-1}$ by multiplication by $u$, $r_{m+1}/r_m=O(m/N)$ up to $m=R_N+1$.

Draw two independent $m$-subsets with probabilities proportional to products of the $\mu_i$. For distinct subsets $A,B'$ transfer an element of $A\setminus B'$ to $B'$. This preserves product weight and gives sizes $m-1,m+1$. If $|A\setminus B'|=l$, there are $l$ transfers and $l+1$ reverse choices. The image determines $l$ by the size of the reverse difference. Thus the probability of inequality is at most $2E_{m-1}E_{m+1}/E_m^2$. The largest atom dominates the collision probability, so
\[
 1-2r_{m+1}/r_m\le\mu_1\cdots\mu_m/E_m\le1,\qquad
 \mu_m=r_m(1+O(m/N)).
\]

To restore the circle let $P$ be monic of degree $j$ and $Q(t)=(1+t)^jP(1/(1+t))$. Then $Q(-1)=1$ and
$\nu_N(|P|^2)\ge2^{-2j-2}\int|Q|^2\dd\sigma_N$
for the spectral measure of $J_N$ at $e$. Its orthonormal polynomials of degree at most $j$ have values at $-1$ bounded by $C^{j+1}$ by the reversed recurrence, since $\inf_{l\ge1}a_l>0$. Expansion and Cauchy--Schwarz yield $h_j\ge e^{-C'(j+1)}$. The arc level is at least $e^{-O((j+1)\log N)}$, so the loss outside the fixed arc is negligible even relatively. The full level is $1/(K_N^\omega\lambda_{N-j}(\omega))$. This proves \eqref{movinglaw}.

\section{When can the normalization be frozen?}\label{freeze}
Theorem~\ref{moving} retains two quantities that depend on $N$. Can we replace them by their limits without changing a small eigenvalue by a significant fraction? The curvature $\beta_N$ is a normalized trace, so an average error in the recurrence suffices. The norm $h_j$ is more sensitive. We compare the last part of the recurrence with a constant one and estimate all degrees up to $R$ at once.

Compare the reversed Jacobi block with constant diagonal $1/2$ and edge $0<a\le1/4$ tending to $1/4$ or equal to it. Write
\[
 D=\sqrt{9/4-4a^2},\quad \beta(a)=2(D^{-1}-3D^{-3}/2),\quad \rho(a)=a^2/D^4 .
\]
The next lemma quantifies how many recurrence coefficients we need to compute the first $R+1$ norms. The proof compares the columns generated by Chebyshev polynomials with an orthonormal family. This controls relative errors even when the norms themselves are exponentially small.

\begin{lemma}\label{columns}
Let $R\to\infty$, $L=\lceil KR\rceil=o(N)$ for sufficiently large fixed $K$. If the maximum coefficient error $\delta$ on the last $L+2$ positions satisfies $L^2\delta=o(1)$, then uniformly for $j\le R$,
\[
 h_j=\rho(a)^j(1+O(L^2\delta+e^{-cL})).
\]
\end{lemma}
\begin{proof}
In reversed coordinates $e=e_0$. Extend $A=(J_N-I/2)/(2a)$ by zero and let $A_0$ be the half-line matrix with zero diagonal and edges $1/2$. For Chebyshev polynomials of the second kind put $W_l=U_l(A)e_0$. Since $U_l(A_0)e_0=e_l$, the recurrence gives
\[
 W_l-e_l=2\sum_{i=0}^{l-1}U_i(A_0)(A-A_0)W_{l-1-i}.
\]
On assembling columns $0,\ldots,L$ each shift has norm at most one. The input columns up to $L-1$ use only the first $L$ coordinates where the difference acts with norm $O(\delta)$. Since $\|U_i(A_0)\|\le i+1$, the matrix of columns differs from the inclusion by at most $CL^2\delta$ times its own norm. Absorption gives $O(L^2\delta)$.

For $z=-1-x=1/2+a(q+q^{-1})$ take $|q|<1$, $q_0=q(-1)$ and $s=(q-q_0)/(1-q_0q)$. Put
\[
 B_{lj}=[s^j]\frac{\sqrt{1-q_0^2}\,q(s)^l}{1+q_0s},\qquad V_j=\sum_{l\ge0}B_{lj}W_l.
\]
By the Chebyshev generating function,
\begin{equation}\label{scalar}
 (zI-J_N)^{-1}e_0=\frac qa\sum_{l\ge0}q^lW_l
 =\frac{q(1+q_0s)}{a\sqrt{1-q_0^2}}\sum_{j\ge0}s^j V_j .
\end{equation}
The columns of $B$ are orthonormal because
$(1-q_0^2)/[(1+q_0s)(1+q_0t)(1-q(s)q(t))]=1/(1-st)$.
On $|s|=1/2$, $|q(s)|\le r_0<1$ uniformly. Thus $|B_{lj}|\le C2^j r_0^l$. The spectral bound on $A$ gives $\|W_l\|\le(l+1)\exp(l\operatorname{arcosh}(1/(4a)))$. Since $a\to1/4$, the tail $l>L$, $j\le R$ costs $O(e^{-cL})$ in operator norm after taking $K$ large. The first $R+1$ columns $V_j$ therefore differ from the isometry $B$ by $O(L^2\delta+e^{-cL})$ in norm. Each distance to the preceding span is one up to this error by the two-sided norm bound.

The coefficients of the resolvent in $x$ are $(-1)^{j+1}U^{j+1}e_0$. Their squared distances to earlier spans divided by $\|Ue_0\|^2$ equal $h_j$. In \eqref{scalar} the common scalar cancels after this normalization. Triangular substitution multiplies the normalized squared distance by $|s'(0)|^{2j}$, where the derivative is in $x$ and $|s'(0)|=|q_0|/(D(1-q_0^2))=a/D^2$.
\end{proof}

For fixed $j$ one can let $R$ increase sufficiently slowly for the lemma to apply with $a=1/4$. This gives $h_j\to64^{-j}$ and completes Theorem~\ref{moving}. For a quantitative version let $\eta_N$ be the maximum of $|a_l-1/4|+|b_l-1/2|$ over $\lfloor N/2\rfloor\le l\le N$, and $\bar\eta_N$ its average over $1\le l\le N$. The constant block has levels $1/2+2a\cos(l\pi/(N+1))$, $1\le l\le N$. Averaging $2t/(1+t)^2$ gives $\beta(a)+O(1/N)$ by integrating the reciprocal of $3/2+2a\cos\theta$ and differentiating in the constant term. The resolvent identity and trace norm bound by the sum of absolute entries give
\[
 |\beta_N-\beta(a)|\le\frac CN\left(1+\sum_{l=1}^N(|a_l-a|+|b_{l-1}-1/2|)\right).
\]
Consequently for $R\to\infty$, $R=o(\sqrt N)$ and $R^2\eta_N+R\bar\eta_N=o(1)$, replacing $\beta_N,h_j$ by $\beta_*,64^{-j}$ in \eqref{movinglaw} costs total logarithmic error $O(R^2/N+R^2\eta_N+R\bar\eta_N+e^{-cR})$.

\paragraph{Failure under slow convergence.}
Let $b_l=1/2$, $a_l=(1-1/\log(l+4))/4$ for $l\ge1$. The infinite matrix has spectrum in $[0,1]$ by row sums after centering and its first coordinate is cyclic. Take its spectral probability. At $j=R=\lfloor\log N\rfloor$ and $a=a_N$, the last-block error is $O(L/(N\log^2 N))$. The average error from $a_N$ is $O(1/\log^2 N)$ by separating $l\le\sqrt N$ and averaging $\log((N+4)/(l+4))$ on the rest. Hence the ratio to the minimum is asymptotic to $(N\kappa(a_N))^j/j!$ where
\[
 \kappa(a)=\beta(a)/\rho(a)=2D(D^2-3/2)/a^2,\qquad
 \log\frac{\kappa((1-t)/4)}{16\sqrt2}=25t/8+O(t^2).
\]
The quotient by the frozen prediction tends to $e^{25/8}$. For any prescribed $R_N\to\infty$ choose $N_l\ge l^4(N_{l-1}+1)$ with $R_{N_l}\ge l$, starting at $l=2$, $N_1=0$. On $N_{l-1}<i\le N_l$ put $a_i=(1-1/l)/4$ with the same diagonal. At $N_l$, $j=l$, the tail error is zero and the average error is $O(l^{-4})$. The same limit follows along this subsequence for one fixed measure.
\section{Relative comparison on a short arc}\label{comparison}
We now prove Theorem~\ref{transfer} for $j=o(N)$. In this range the Gaussian approximation in Section~\ref{arc} may already have a large relative error, even for the Hilbert matrix. We instead compare the two inverse matrices on the same arc. First we truncate their resolvent expansions far enough to preserve the singular value of interest. We then vary the scalar weight continuously between the two problems. The derivative of the logarithm of the level is controlled by the second angular moment of its singular function.

\subsection{Choosing the truncation}
Assume the rate hypothesis of Theorem~\ref{transfer}. Use the reversed Jacobi matrix and the fixed arc of Section~\ref{arc}. Denote its two scalar weights by $W_\omega,W_0$, with the latter from Lebesgue measure. Uniformly there,
\[
 e^{-CN\theta^2}\le W_i\le e^{-cN\theta^2},\qquad
 V=\log(W_\omega/W_0),\qquad |V|\le C\theta^2 .
\]
Indeed $\log W_i=\operatorname{tr} f_\theta(J_N^i)$ with $f_\theta(t)=\log(1-2t(1-\cos\theta)/(1+t)^2)$. The two blocks differ by bounded trace norm by summability of coefficient differences. Integrate the trace derivative along their line segment using $\sup|f_\theta'|=O(\theta^2)$. The derivative formula follows by cyclicity for polynomials, then by uniform approximation of the derivative.

Set $m=j+1$, $x=m/N$, $L=\lceil A m\log(e/x)\rceil$ for a sufficiently large fixed $A$. Write $z=-e^{\ii\theta}=1/2+(q+q^{-1})/4$ with $|q|<1$, $q_0=-3+2\sqrt2$. Put
\[
 b(\theta)=\frac{4q(1,q,\ldots,q^L)^t}{\|4q_0(1,q_0,\ldots,q_0^L)\|},\quad
 B_t f=\int_{-r}^r b(\theta)W_t^{1/2}f(\theta)\frac{\dd\theta}{2\pi},
 \qquad W_t=W_0e^{tV},\quad 0\le t\le1 .
\]
The vector function $b$ is bounded independently of $L$ on a fixed complex disk of radius greater than $2r$ after decreasing $r$. All $W_t$ satisfy the same Gaussian bounds. Denote the $m$th largest eigenvalue of $B_t B_t^*$ by $\mu_m(t)$.

\begin{lemma}\label{truncate}
Uniformly in $t$, $s_m(B_t)\ge e^{-C_0m\log(e/x)}$ with $C_0$ independent of $A\ge1$. Moreover
\begin{equation}\label{compare}
 \log\frac{K_N^\omega\lambda_{N-j}(\omega)}{K_N^0\lambda_{N-j}(0)}
 =-\log\frac{\mu_m(1)}{\mu_m(0)}+O(x^2\log^2(e/x)+x^3).
\end{equation}
\end{lemma}
\begin{proof}
On $[-\delta,\delta]$, $\delta=\sqrt x$, $W_t\ge e^{-Cm}$ and $|q|\ge c$. Projection on the tangent at zero gives $|q(\theta)-q(\phi)|\ge c|\theta-\phi|$. If $P$ is a polynomial of degree below $m$ with unit coefficient norm, then
\[
 \left(\int_{-\delta}^\delta |P(q(\theta))|^2\dd\theta\right)^{1/2}
 \ge\sqrt{\delta/m}\,(c\delta)^{m-1}.
\]
Choose a point in the middle half of each of $m$ equal cells where the value is bounded by the norm times $\sqrt{m/\delta}$. In Lagrange interpolation the numerator coefficient norm is at most $2^{m-1}$ and denominator $i$ is at least $(c\delta/m)^{m-1}i!(m-1-i)!$, $0\le i<m$. Summing the reciprocal factorial products gives $2^{m-1}/(m-1)!$. The factorial lower bound gives the claim, with $m=1$ immediate. Apply it to $B_t^*$ on the first $m$ coordinates and use min--max.

For either endpoint weight the exact normalized arc factor has vector $(zI-J_N)^{-1}e_0/\|(-I-J_N)^{-1}e_0\|$ by Section~\ref{arc}. Use the first series in \eqref{scalar} with $a=1/4$. The tail after $L$ has norm $O(e^{-cL})$ since $\|W_l\|\le l+1$ for the Chebyshev columns. The retained column matrix differs from inclusion by $O((L/N)^2)$ as in Lemma~\ref{columns}, since $L=o(N)$. The normalization at $-1$ has the same relative accuracy including the tail, as the resolvent vector there has norm at least $1/2$. Hence up to an additive operator error $O(e^{-cL})$, the exact factors are the two $B_t$ multiplied on the left by maps whose singular values are $1+O((L/N)^2+e^{-cL})$. Choose $cA>C_0+4$. The additive error is then relatively $O(x^3)$ through singular value $m$. The omitted circle costs $O(e^{-c'N})$ in squared singular values, also relatively $O(x^3)$ since $m\log(e/x)=o(N)$. Inversion gives \eqref{compare}.
\end{proof}

\subsection{A concentration estimate for each level}
\begin{lemma}\label{localize}
If $v$ is any unit eigenvector for $\mu_m(t)$, put $f=B_t^*v/\sqrt{\mu_m(t)}$. Then for $k=1,2$,
\[
 \int_{-r}^r\theta^{2k}|f(\theta)|^2\frac{\dd\theta}{2\pi}\le C_k x^k.
\]
\end{lemma}
\begin{proof}
The function $f/\sqrt{W_t}$ extends analytically to the fixed disk by conjugate reflection of $b$ and has modulus at most $C e^{C_0m\log(e/x)}$ there. Take its Taylor polynomial of degree $d=\lceil Dm\rceil$. By Cauchy's estimate and the Gaussian moment integral, the weighted $L^2$ error is at most
\[
 C e^{C_0m\log(e/x)}(C_1\sqrt{(d+1)/N})^{d+1}.
\]
This is at most $x^3$ for all sufficiently small $x$ if $D>2C_0+8$, by taking logarithms. The weighted polynomial has norm at most two.

For every polynomial $P$ of degree at most $d$ we have
\[
 \int_{-r}^r\theta^{2k}|P|^2 W_t\dd\theta\le C_k((d+1)/N)^k\int_{-r}^r|P|^2 W_t\dd\theta .
\]
Normalize the last integral to one and put $\eta=\sqrt{(d+1)/N}$. On $[-\eta,\eta]$ the unweighted norm is at most $e^{C(d+1)}$. Interpolate on the middle halves of $d+1$ equal cells as above, now in the real variable. For $|y|\ge1$ this gives
$|P(\eta y)|\le\eta^{-1/2}e^{C'(d+1)}(1+|y|)^d$.
Outside $|y|\le K$ for large fixed $K$, the factor $e^{-c(d+1)y^2}$ absorbs both growing terms after squaring. The Jacobian cancels $\eta^{-1}$ and the remaining integral against $|y|^{2k}$ is bounded. Inside use normalization. The discarded $L^2$ error contributes at most $O(x^3)$ to the moments on the bounded arc.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{transfer}]
Differentiation gives $(B_tB_t^*)'=B_t M_V B_t^*$, with $M_V$ multiplication by $V$. Thus for a simple level
\[
 (\log\mu_m)'=\int V|f|^2\dd\theta/(2\pi)=O(x).
\]
At multiplicity the derivative of each differentiable branch is a Rayleigh value of the derivative restricted to the eigenspace. This follows also by projecting the difference equation onto the eigenspace and passing to a convergent subsequence of unit vectors. Lemma~\ref{localize} holds for all such vectors. Ordered eigenvalues are Lipschitz by min--max at fixed $N$ and their logarithms absolutely continuous by Lemma~\ref{truncate}. Integration and \eqref{compare} prove the first estimate since $x^2\log^2(e/x)=o(x)$. Subtract the case $j=0$ to obtain the second.

For a Jacobi weight with positive analytic factor, \cite[Theorem 1.10]{KM} gives the rate hypothesis after affine rescaling. For a continuous positive $g$ approximate $\log g$ uniformly by a polynomial within $\eps$ and exponentiate. Min--max bounds the eigenvalue ratios between $e^{-\eps}$ and $e^\eps$. The same holds for $K_N$ by the extremal formula $\sup_{\deg P<N}|P(-1)|^2/\int|P|^2\dd\omega$. First take the upper limit in $N$, then let $\eps$ decrease to zero. This proves the qualitative assertion.
\end{proof}

\subsection{A slope and a limitation}
\begin{proposition}
For $\dd\omega=(1+t)\dd t$ and fixed $j$,
\[
 D_{N,j}=(1/2-5\sqrt2/16)j/N+o(N^{-1}),\qquad
 \lim_{N\to\infty}\frac1N\sum_{l=0}^{N-1}D_{N,l}
 =\log\frac{(3+2\sqrt2)^2}{32}>0 .
\]
For $\dd\omega=(1+3t^2)\dd t$ the fixed-index slope is $0.1034245278\ldots$.
\end{proposition}
\begin{proof}
For fixed $l$, interpolation on an arc of width $N^{-1/2}$ gives $s_l(B_t)\ge c_l N^{-1/4-(l-1)/2}$. Taylor expansion of $b$ to degree $l-1$ costs $O_l(N^{-1/4-l/2})$ in operator norm by Gaussian integration. Thus the first $l$ right singular vectors are within $O_l(N^{-1/2})$ of $\sqrt{W_t}$ times the polynomials of degree below $l$ by applying the adjoint to each left vector and dividing by its singular value. The same bound on the error of a rank $l$ approximation separates consecutive singular values. On scaling $y=\sqrt N\theta$ and extending by zero, the corresponding weighted monomials in $y$, after a common scalar normalization, converge in $L^2$ to $y^i e^{-\beta_*y^2/4}$ by Gaussian domination. The limiting Gram matrices are nonsingular. Nested subspaces and orthogonality therefore identify successive unit vectors up to phase with normalized Hermite functions. This works along any $t_N$. Lemma~\ref{localize} bounds fourth moments in $y$, so the second moments converge by uniform integrability. The Hermite recurrence gives $N\int\theta^2|f|^2\dd\theta/(2\pi)\to(2j+1)/\beta_*$.

Let $P_l$ denote monic Lebesgue polynomials and $\Phi(z)=2z-1+2\sqrt{z(z-1)}\sim4z$. Then $P_{l+1}/P_l\to r(z)=\Phi(z)/4$ locally uniformly outside $[0,1]$. Indeed the reciprocal is the extreme diagonal resolvent entry of the reversed Jacobi block by cofactors. Its moments converge by finite paths to those for the free half-line recurrence. The limit solves $m=1/(z-1/2-m/16)$ with $m\sim1/z$, giving $4/\Phi$. Local uniformity follows by the common resolvent bound.

For either polynomial weight $w$, expand $wP_N^w$ in $P_N,\ldots,P_{N+\deg w}$ by orthogonality. Its leading coefficient is fixed and the other coefficients are determined by vanishing at the roots $\xi$ of $w$. Dividing by $P_N$ gives a limiting Vandermonde system at the distinct $r(\xi)$. Thus $P_N^w/P_N$ tends to a nonzero constant times
\[
 A_w(z)=\prod_{w(\xi)=0}\frac{\Phi(z)-\Phi(\xi)}{z-\xi}.
\]
Removable values and convergence of derivatives follow by Cauchy's formula around each root. Hence $V(\theta)=v_N\theta^2+O(\theta^4)$ uniformly on a sufficiently small arc by evenness, with
$v_N\to v_w=\Re[(\log A_w)'(-1)-(\log A_w)''(-1)]$.
Integrate the level derivative and subtract the bottom case in \eqref{compare}. The slope is $-2v_w/\beta_*$. For $1+t$, $v_w=5/64-\sqrt2/16$. For the second weight insert $\xi=\pm\ii/\sqrt3$.

Finally write $\rho=3+2\sqrt2$. For $1+t$ the determinant ratio is $\det(I+J_N)=(-1)^NP_N(-1)$ in the Lebesgue orthonormal basis. Its normalized logarithm tends to $\log(\rho/4)$. With $r_l=P_{l+1}/P_l$, the monic modified polynomial is $(P_{l+1}-r_l(-1)P_l)/(z+1)$. Its value at $-1$ changes by the factor $r_l'(-1)$ and its squared norm by $-r_l(-1)$ by orthogonality. Thus $K_N^\omega/K_N^0\to |r'(-1)|^2/(-r(-1))=\rho/8$ by weighted averaging. Theorem~\ref{transfer} gives the inverse ratio for the minima. Subtraction proves the mean formula. Since $|D_{N,l}|\le\log2$ by min--max, a positive fraction of levels stays separated from zero even after removing sufficiently small fractions at both ends.
\end{proof}

\section{Where the factorial approximation breaks down}\label{scales}
Only here do we use the Hilbert lower-edge estimates of \cite[Sections 5--6]{Hilbert}. Write $\ell_j=j+1/2$, $R_j=\sqrt{2\pi}\,\ell_j^{\ell_j}e^{-\ell_j}/j!$ and $\mathcal S(v)=S(1)-S(Q^{-1}(1-v))$ with the notation of that paper. Here $Q(M)$ counts the fraction of levels up to the auxiliary parameter $M$, and $S(M)$ gives the exponential decay rate at that parameter. Thus $\mathcal S(v)$ measures the decrease in the action as we move a fraction $v$ of the spectrum away from the bottom. To expand this difference we use the derivative formulas from \cite{Hilbert}. With $K$ the complete elliptic integral in the parameter convention, $t_+=(1+\sqrt{1-M})/2$, $m=(1-t_+)/t_+$, the derivatives are
\[
 Q'(M)=\frac{K(1-m)}{2\pi\sqrt{Mt_+}},\qquad S'(M)=\frac{K(m)}{\sqrt{Mt_+}},\qquad Q(1)=1 .
\]
For either class in Theorem~\ref{transfer}, uniformly for $j=o(N)$,
\[
 \frac{\lambda_{N-j}(\omega)}{\lambda_N(\omega)}=
 \frac{R_j}{R_0}\exp\{N[\mathcal S(\ell_j/N)-\mathcal S(\ell_0/N)]\}(1+o(1)).
\]
Indeed for the Hilbert matrix the logarithmic error above $j=N^{1/4}$ is $O(j^{-1/4}\log(eN/j))=o(1)$ and $R_j\to1$. Below this threshold the factorial estimate of \cite{Hilbert} has error $O((j+1)^3/N)$ and agrees with the displayed formula by the expansion below. Then apply Theorem~\ref{transfer}.

For $t=\sqrt{1-M}$, $u=2t/(1+t)$, $F=2K(u)/\pi$,
\[
 \frac{\dd v}{\dd t}=\frac{t F}{\sqrt{2(1-t^2)(1+t)}},\qquad
 \frac{\dd}{\dd t}\mathcal S'(v(t))=-\frac{2}{t(1-t)F^2}.
\]
The second identity follows by differentiating $2\pi K(1-u)/K(u)$ using the Wronskian $-\pi/(4u(1-u))$ in the order $K(u),K(1-u)$. This follows from $(u(1-u)K')'=K/4$ and the logarithmic expansion $K(1-u)\sim\log(4/\sqrt u)$ at zero. Substitution of $F=\sum_{l\ge0}(\binom{2l}{l}/4^l)^2u^l$ and integration give, for $d=t^2$,
\begin{align*}
 v&=\frac{d}{2\sqrt2}(1+11d/32+195d^2/1024+O(d^{5/2})),\\
 \mathcal S'&=\log(64/d)-5d/8-269d^2/1024+O(d^{5/2})\\
 &=\log(16\sqrt2/v)-9\sqrt2\,v/16-71v^2/256+O(v^{5/2}).
\end{align*}
Consequently for $j=O(N^{2/3})$,
\[
 \log\frac{\lambda_{N-j}(\omega)j!}{\lambda_N(\omega)(16\sqrt2 N)^j}
 =-\frac{9\sqrt2}{32}\frac{j(j+1)}N
 -\frac{71}{768}\frac{\ell_j^3-\ell_0^3}{N^2}+o(1).
\]
The integrated series error is $O(Nv^{7/2})=O(N^{-1/6})$. This precision does not isolate a fixed-$j$ coefficient of order $1/N$.

For $j/\sqrt N\to b>0$ the ratio to the factorial model tends to $\exp(-9\sqrt2 b^2/32)$. Even the moving expression in \eqref{movinglaw} cannot have vanishing relative error there for Lebesgue measure. Indeed Lemma~\ref{columns} alone applies to $R=O(\sqrt N)$ tending to infinity since $L^2\delta=O(1/N)$ for the Legendre recurrence, and $\beta_N-\beta_*=O(1/N)$. Its predicted ratio to the minimum is thus asymptotic to the uncorrected factorial model.

\section{Three applications at fixed distance from the bottom}
Here $j$ is fixed. In the first two examples the local operator represents the inverse itself. In the third it represents an inverse factor, so the singular values enter twice. All three calculations require the absolute mass of the local measures.

\subsection{A single maximum on a Cauchy grid}
Let $t_i=(i+1/2)/N$, $x_i=z(t_i)$ and $\delta_i=z'(t_i)/N$ for $0\le i<N$, with $z$ analytic, $z(0)>0$ and $z'>0$ on $[0,1]$. Suppose
\[
 V(t)=2\int_0^1\log\frac{z(t)+z(s)}{|z(t)-z(s)|}\dd s
\]
has a unique maximum at an interior point $t_*$, with $\beta=-V''(t_*)>0$. Write $x_*=z(t_*)$, $v_*=z'(t_*)$. For the matrix with entries $\sqrt{\delta_i \delta_l}/(x_i+x_l)$ we obtain
\[
 \lambda_{N-j}\sim\frac{8\pi^2x_*}{v_*}\sqrt{\frac{N\beta}{2\pi}}\,
 e^{-NV(t_*)}\frac{(4\beta x_*^2N/v_*^2)^j}{j!}.
\]
For the full spectrum under additional hypotheses see \cite{full}.

By the Cauchy determinant formula applied to cofactors, diagonal signs reduce the inverse to the matrix with entries $\sqrt{w_iw_l}\,2\sqrt{x_i x_l}/(x_i+x_l)$, where
\[
 w_i=\frac{2x_i}{\delta_i}\prod_{l\ne i}\left(\frac{x_i+x_l}{x_i-x_l}\right)^2
 =\frac{z'(t_i)e^{NV(t_i)}}{8\pi^2Nz(t_i)}(1+O(N^{-1}))
\]
on compact interior intervals. Indeed the sum of $-\log|t_i-t_l|$ off the diagonal equals $(N-1)\log N-\log(i!(N-1-i)!)$. Stirling gives $N$ times the integral minus $\log(2\pi N)+O(N^{-1})$. Midpoint summation for the smooth remainder removes the diagonal value $\log(2x_i/z'(t_i))$. Up to the endpoints the log error relative to $NV(t_i)$ is $O(\log N)$.

Thus $\sum_i w_i\sim v_*e^{NV(t_*)}\sqrt{2\pi/(N\beta)}/(8\pi^2x_*)$. The normalized masses in $\sqrt N(t_i-t_*)$ converge in moments to a normal law of variance $1/\beta$, by Gaussian domination near the maximum and exponential loss outside. With $U=(z-x_*)/(z+x_*)$ the kernel is
$\sqrt{1-U(t)^2}\sqrt{1-U(s)^2}/(1-U(t)U(s))$.
Now $d_0$ in the derivative formula equals one and $\rho=v_*^2/(4x_*^2)$, giving the claim by \eqref{jetlaw}.

For $z(t)=t$ the smoothness argument at zero is replaced by
\[
 w_i=(2i+1)\left[\frac{(N+i)!}{(i!)^2(2i+1)(N-1-i)!}\right]^2 .
\]
Stirling gives the same estimates with $V(t)=2[(1+t)\log(1+t)-2t\log t-(1-t)\log(1-t)]$. Restriction to a small fixed neighborhood is valid since for a positive matrix $B$ and projection $P$, writing $r=\operatorname{tr}((I-P)B)$ gives $\|B-PBP\|\le r+2\sqrt{r\operatorname{tr}B}$ by factoring through $B^{1/2}$. Here $r/\operatorname{tr}B$ is exponentially small. We recover $t_*=1/\sqrt2$, $\beta=8\sqrt2$, $V(t_*)=4\log(1+\sqrt2)$ and the factor $16\sqrt2 N$ per step before division by $j!$.

\subsection{A Gaussian matrix}
For $K_{il}=\exp(-(i-l)^2/(2cN))$, $c>0$ fixed, put
\[
 u=e^{-1/(2c)},\quad D=\frac{u}{c(1-u)},\quad R=\frac{1-u}{1+u},\quad
 F(s)=\int_0^s\log(1-e^{-t/c})\dd t .
\]
With $\gamma=F(1)-4F(1/2)$ the formula is
\[
 \lambda_{N-j}\sim 8\pi c\sqrt{\frac u{1+u}}N e^{-N\gamma}
 \frac{(16cuN/(1+u))^j}{j!}.
\]
To see the local kernel put $Q=e^{-1/(cN)}$, $P_m=\prod_{l=1}^m(1-Q^l)$ and take the lower triangular matrix
\[
 L_{mk}=(-1)^{m-k}Q^{(m-k)/2}\frac{\sqrt{P_m}}{P_kP_{m-k}} .
\]
Expansion by induction gives $\sum_k\sqrt{P_m}L_{mk}Q^{k^2/2}z^k=Q^{m^2/2}\prod_{a=0}^{m-1}(z-Q^{-a})$. At $z=Q^{-l}$ multiplication by $Q^{l^2/2}$ gives zero for $l<m$ and $P_m$ for $l=m$. Thus $LKL^*=I$.

Let $M=N-1$, $z=(k-M/2)/N$, $a_k=|L_{Mk}|$. Signs separate into row and column signs. On $l\le\eta N$, $|z|\le\eta$ for small fixed $\eta$,
\[
 \frac{|L_{M-l,k}|}{a_k}=b_{l,N}(z)=Q^{-l/2}\prod_{s=0}^{l-1}
 \frac{1-Q^{M/2-Nz-s}}{\sqrt{1-Q^{M-s}}}.
\]
The discarded entries have exponentially smaller norm than $e^{N\gamma/2}$. Indeed, splitting off $\log(t/c)$ and using Stirling and the trapezoid rule gives
\[
 P_m\sim e^{NF(s)}\sqrt{2\pi cN(1-e^{-s/c})},\qquad s=m/N
\]
uniformly away from zero, with $\log P_m=NF(s)+O(\log N)$ everywhere. Thus $N^{-1}\log |L_{mk}|^2$ differs from $F(s)-2F(k/N)-2F(s-k/N)$ by $O(N^{-1}\log N)$. Strict convexity gives the maximum at $k/N=s/2$, and $(F(s)-4F(s/2))'=\log\coth(s/(4c))>0$. The same exponential saving holds in $L^*L$ relative to $e^{N\gamma}$ by the product norm inequality.

In a small complex disk each factor including $Q^{-1/2}$ is bounded in modulus by a constant below one, by continuity from $\sqrt R$. Consequently $\sum_{l\le\eta N}b_{l,N}(z)b_{l,N}(w)$ converges locally analytically to $(1-U(z)U(w))^{-1}$ with $U(z)=(1-ue^{z/c})/\sqrt{1-u^2}$. At $X=\sqrt N z$ bounded, the product asymptotic gives
\[
 a_k^2\sim e^{N\gamma}N^{-3/2}
 \frac{Ru\sqrt{1-u^2}}{(2\pi c)^{3/2}(1-u)^2}e^{-2DX^2}.
\]
The shift $M=N-1$ contributes $R$. Local strict curvature gives Gaussian domination and hence convergence in moments. Summing with mesh $N^{-1/2}$ yields
$\sum a_k^2/(1-R)\sim e^{N\gamma}\sqrt{(1+u)/u}/(8\pi cN)$.
The variance is $1/(4D)$, $d_0=1/(1-R)$ and $\rho=D^2R/(1-R)^2$. Substitution in \eqref{jetlaw} proves the formula.

\subsection{A square Fourier block}
Slepian's discrete concentration problem \cite{Slepian} uses a continuous frequency band and leads to a sinc matrix. The finite Fourier block below samples frequencies on a periodic grid.

Take $N$ consecutive rows and columns of the unitary Fourier matrix of size $bN$, for a fixed integer $b\ge2$. Denote the block by $A$, set $\alpha=2\pi/b$, and let $\lambda_i$ be the eigenvalues of $A^*A$. Then
\[
 \lambda_{N-j}\sim 8bN e^{-N\gamma}
 \left(\frac{(8N/\alpha)^j}{j!}\right)^2,\qquad
 \gamma=4\int_0^{1/2}\log\cot(\alpha s/2)\dd s .
\]
The singular values of $A$ have a single factorial.

\paragraph{Step 1. Interpolation.}
Up to phases and conjugation the entries are $w_i^k/\sqrt{bN}$, where $X_i=(i-(N-1)/2)/N$ and $w_i=e^{\ii\alpha X_i}$. Write $P(z)=\prod_i(z-w_i)$. Lagrange interpolation followed by Parseval identifies the singular values of $A^{-1}$ with those of the map from Euclidean space into $L^2(\dd y/(2\pi))$ with columns
\[
 \sqrt{bN}\frac{P(z)}{(z-w_i)P'(w_i)},\qquad z=-e^{\ii y},\quad |y|\le\pi .
\]

\paragraph{Step 2. Localization.}
Put $B=\int_{-1/2}^{1/2}\log(2\cos(\alpha t/2))\dd t$ and
$f(t)=\int_0^t\log(2\sin(\alpha s/2))\dd s$. For bounded $X=\sqrt N X_i$, $Y=\sqrt N y$,
\[
 |P(-e^{\ii y})|\sim e^{NB-d_yY^2},\quad
 |P'(w_i)|\sim bN e^{2Nf(1/2)+d_xX^2},
 \quad d_y=\frac{\tan(\alpha/4)}{2\alpha},\quad d_x=\frac\alpha2\cot(\alpha/4).
\]
Midpoint summation for $\log|2\cos((y-\alpha t)/2)|$ gives the first estimate since the second derivative of its integral at zero is $-2d_y$. The derivative product splits into lengths $i,N-1-i$. After removing $\log(\alpha s)$, Stirling and the trapezoid rule give, for $t=m/N$ bounded away from zero,
\[
 \prod_{l=1}^m 2\sin(\alpha l/(2N))\sim e^{Nf(t)}\sqrt{2bN\sin(\alpha t/2)} .
\]
At $t=1/2\pm X_i-1/(2N)$ the half-step corrections cancel the sine factors. Local curvature yields Gaussian majorants for both squared weights in the interpolation formula.

For the tails, $f(t)+f(1-t)$ has a unique minimum at $1/2$ by monotonicity of sine on this range, with log product error $O(\log N)$ even at the endpoints. The integral of the log cosine has a unique maximum at zero modulo $2\pi$. Its derivative on $(0,\pi)$ is
$\alpha^{-1}\log|\cos((y+\alpha/2)/2)/\cos((y-\alpha/2)/2)|<0$
where finite, and the integral is continuous. Cancel $z-w_i$ before bounding the numerator. Truncating the logarithm from below at $-L$ gives uniformly convergent midpoint sums for each fixed $L$, with omission error $O_L(1/N)$ for the average. The integral changes by $O_\alpha(e^{-L})$ uniformly, by integration at a simple zero. Choose $L$ so this change is smaller than half the loss outside the chosen neighborhood. Since $\gamma=2B-4f(1/2)$ the omitted operator has Hilbert--Schmidt norm $O(e^{N(\gamma/2-c)})$ for some $c>0$.

\paragraph{Step 3. The two measures.}
In the retained neighborhoods let
\[
 S_x=\sum_i |P'(w_i)|^{-2}\sim\frac{\sqrt N e^{-4Nf(1/2)}}{(bN)^2}\sqrt{\frac{\pi}{2d_x}},
 \qquad S_y=\int |P(-e^{\ii y})|^2\frac{\dd y}{2\pi}
 \sim\frac{e^{2NB}}{2\pi\sqrt N}\sqrt{\frac{\pi}{2d_y}} .
\]
After removal of phases and normalization to probabilities the scalar satisfies
$(b_N^*)^2=bN S_x S_y\sim e^{N\gamma}/(2bN)$, since $d_xd_y=1/4$. The limiting variances have product $1/(16d_xd_y)=1/4$. For $A_1=e^{\ii y}$ and $A_2=e^{\ii\alpha X_i}$ the kernel is
\[
 -\frac1{A_1+A_2}=\frac{-2}{(1+A_1)(1+A_2)}
 \left(1-\frac{A_1-1}{A_1+1}\frac{A_2-1}{A_2+1}\right)^{-1}.
\]
Thus $|d_0|=1/2$, $\rho=\alpha/4$. The inverse square of \eqref{jetlaw} gives the stated eigenvalue.

\section{Numerical checks}
We first test the transition in Section~\ref{scales}. The plotted error is
$\log[(\lambda_{N-j}/\lambda_N)j!/(16\sqrt2 N)^j]$ for the Hilbert matrix. At $j=\lfloor\sqrt N\rfloor$ its values are $-0.38223,-0.43137,-0.42276$ in increasing order of $N$. Adding $9\sqrt2 j(j+1)/(32N)$ leaves $-0.00934,-0.00710,-0.00513$.

\begin{center}
\includegraphics[width=.97\linewidth]{edge.pdf}\\
\small Figure 1. The Hilbert transition. The dashed curve is $-9\sqrt2 x^2/32$.
\end{center}
The calculation uses 112 decimal digits and the last 64 rows of the triangular coefficient matrix of shifted orthonormal Legendre polynomials. The omitted positive sum of outer products has norm bounded by the sum of squared row $\ell^1$ norms. Relative to the smallest retained level used in each plot, the computed bound is below $2\cdot10^{-36}$. This truncation check does not bound roundoff.

For the first three rows below we divide the computed eigenvalue by its fixed-index prediction. The last two rows test the inverse ratios in Section~\ref{local} by taking $s_1/s_{j+1}$ times $(\alpha)_j/N^j$ for the kernel $\sum_{l<N}(\alpha)_l(xy)^l/l!$. We use the truncated Gaussian density proportional to $e^{-Nx^2/2}$ on $[-1/2,1/2]$ and the uniform law on $[-\sqrt{3/N},\sqrt{3/N}]$, respectively. Both limiting scaled variances are one. The uniform case has $h_2=4/5$ instead of $2$, so its last entry approaches $5/2$.
\begin{center}
\begin{tabular}{lrrr}\toprule
$N=48$, 125 decimal digits & $j=0$ & $j=1$ & $j=2$\\\midrule
Gaussian matrix, $c=0.4$ &1.00741&1.04743&1.12827\\
Fourier Gram matrix, $b=2$ &0.98089&0.94846&0.88629\\
Fourier Gram matrix, $b=3$ &0.98528&0.96020&0.91155\\
Gaussian measure, $\alpha=3/2$ &1&1.00223&1.02973\\
Uniform measure, $\alpha=1$ &1&0.99903&2.49499\\\bottomrule
\end{tabular}
\end{center}

\paragraph{Use of AI.}
ChatGPT contributed to the derivations, drafting and numerical tests. Claude independently tested Theorem~2 on the Hilbert matrix at $N=100,200$ for selected indices up to $j=12$, read the proof of Theorem~3 and supplied numerical comparisons for weighted Hankel matrices, Gaussian matrices and Fourier blocks. Claude reviewed the structure of the transfer argument and the interlacing step for neighboring Gaussian integrals. This review did not cover Sections~3--5 line by line. The paper has not been formally verified or peer reviewed.

\end{document}